\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\ind}{\mathbf1}
\newcommand{\eps}{\varepsilon}
\newcommand{\sech}{\operatorname{sech}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\arctanh}{\operatorname{arctanh}}
\title{Sharp spectral asymptotics for\\weighted Cauchy matrices on perturbed grids}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $y_j=j+O(1)$ be positive increasing nodes with a positive lower bound on their gaps. For $\alpha>0$ and $b=2m+\alpha-1>0$ we prove that the $k$th eigenvalue of the matrix $(y_i y_j)^{-m}/(y_i^\alpha+y_j^\alpha)$ is asymptotic to
$C(\alpha,b)k^{-b/2}\exp(-\pi\sqrt{2bk/\alpha})$, with an explicit beta-function constant independent of the perturbation. We combine a constrained energy comparison for the first part of the grid with a continuous evaluation problem on the remaining part. The resulting counting formula has remainder $o(t)$ at threshold $e^{-t}$. For the Hausdorff moment map after $m$ integrations we obtain the equivalent
$\sqrt{2\pi}(2e/\sqrt m)^m k^{-m/2}\exp(-\pi\sqrt{mk})$ for each positive integer $m$.
\end{abstract}

\section{Statement and context}
Let
\begin{equation}\label{grid}
 0<y_0<y_1<\cdots,\qquad y_j=j+O(1),\qquad
 \inf_{j\ge0}(y_{j+1}-y_j)>0 .
\end{equation}
For fixed $\alpha>0$, $m\in\R$ and $b=2m+\alpha-1>0$ define
\[
 P_{ij}=\frac{(y_i y_j)^{-m}}{y_i^\alpha+y_j^\alpha},\quad
 N(t)=\#\{k:\lambda_k(P)>e^{-t}\}.
\]
Eigenvalues are numbered from one in decreasing order with multiplicities. Write
\[
 I=\frac{\pi^2}{\alpha},\quad \mu=\frac{\log2}{\alpha},\quad
 G=\frac1\pi\mathrm B\left(\frac12+\frac1{2\alpha},\frac12\right),\quad
 c=\log\frac{2\pi}{\alpha},\quad \gamma_0=c+b\mu+b\log(IG),
\]
where $\mathrm B$ is Euler's beta function.
\begin{theorem}\label{main}
For every grid satisfying \eqref{grid},
\begin{equation}\label{count}
 2bI N(t)=t^2-2bt\log t+2(\gamma_0+b)t+o(t)\qquad(t\to\infty).
\end{equation}
Consequently, as $k\to\infty$,
\begin{equation}\label{law}
 \lambda_k(P)\sim C(\alpha,b)k^{-b/2}e^{-\pi\sqrt{2bk/\alpha}},
 \qquad C(\alpha,b)=\frac{2\pi}{\alpha}
 \left(e^{1+\mu}G\sqrt{\frac I{2b}}\right)^b .
\end{equation}
\end{theorem}
The estimates may depend on the grid and both parameters. In particular no uniformity as $\alpha$ or $b$ tends to zero is asserted.

For integer $m\ge1$ write $A_m:L^2(0,1)\to\ell^2(\{1,2,\ldots\})$ for the integrated Hausdorff moment operator
\[
 (A_m f)_j=\int_0^1 x^{j-1}\int_0^x
 \frac{(x-u)^{m-1}}{(m-1)!}f(u)\,du\,dx .
\]
For $m=1$, Gerth and Hofmann \cite[Open Question 2]{GH} asked about the degree of ill-posedness of this composite problem. Hofmann and Math\'e \cite{HMa} derived upper and lower bounds for its singular values.
\begin{corollary}\label{mom}
For every fixed positive integer $m$,
\begin{equation}\label{moment}
 \sigma_k(A_m)\sim \sqrt{2\pi}
 \left(\frac{2e}{\sqrt m}\right)^m k^{-m/2}e^{-\pi\sqrt{mk}} .
\end{equation}
\end{corollary}

\paragraph{Earlier results.}
The anonymous preprint \cite[Theorem 3]{HM} gives the leading counting law on shifted power grids, including a joint limit with the section size. In its notation the power of the nodes is $q=\alpha$, the weight exponent is $r=m$ and its parameter $2r+q-1$ is our $b$. For the infinite section the result is $N(t)\sim t^2/(2bI)$. Its Theorem 1 gives $-\log\sigma_k(A_m)\sim\pi\sqrt{mk}$. We use the reduction and projected Gram identity of \cite[Sections 5.1 and 5.4]{HM} and give the details in Section~\ref{apps}. The distinction between a logarithmic estimate and an equivalent matters here. For example, $\sigma_k(A_m)e^{\pi\sqrt{mk}}$ tends to zero, with the exact power and constant in \eqref{moment}.

Related results include Laptev's continuous kernel asymptotics \cite{Lap}, Widom's Hankel matrix estimates \cite{Wid} and the study of generalized Hilbert matrices by Kindermann \cite{Kind}. The discrete logarithmic gas in \cite{HM} exploits Cauchy's determinant formula. We develop the method of \cite{Z24,Z25} for general powers and separated bounded perturbations of the lattice. The extra terms in \eqref{count} determine the relative asymptotics. Our argument concerns the infinite operator with $b>0$. The cases $(\alpha,b)=(2,1)$ and $(1,2)$ recover the diffusion and single-integration formulas of \cite{Z24,Z25}. We give the proof without using the spectral conclusions of those papers.

\paragraph{Organization.}
The proof computes the trace of a smoothed spectral projection. Sections 2--4 treat the first indices, where the restriction of at most one point per cell contributes to the constant. Sections 5--6 compare the remaining sum with a continuous problem. The two cutoff terms cancel in Section 7, which also removes the smoothing. Section 8 gives applications and Section 9 reports computations.

\section{Principal minors and energy}
The functions $y_j^{-m}e^{-y_j^\alpha s}$ in $L^2(0,\infty)$ have Gram matrix $P$. Since $P_{jj}=y_j^{-1-b}/2$, the operator is positive and trace class. Every finite principal minor is positive by Cauchy's determinant identity. Put
\[
 x_j=\log y_j,\qquad R_t=e^tP(1+e^tP)^{-1},\qquad M(t)=\Tr R_t .
\]
Assign a finite set $S$ of indices probability $e^{t|S|}\det P_{S,S}/\det(1+e^tP)$. The principal minor expansion, followed by differentiation in one row weight, gives $\Pr(j\in S)=(R_t)_{jj}$. Indeed the row perturbation differentiates the log determinant to the corresponding resolvent diagonal. Finite sections pass to the limit by trace norm convergence and monotone convergence of the positive sums. The negative log of the unnormalized weight is
\begin{equation}\label{gas}
 \sum_{j\in S}((1+b)x_j+\log2-t)
 +\sum_{\substack{i<j\\i,j\in S}}K(x_j-x_i),\qquad
 K(v)=2\log\coth(\alpha|v|/2).
\end{equation}

For any subset of the nodes in a unit interval $[l,l+1)$ of the logarithmic axis, condition on the configuration outside the subset. Comparison with the empty subset bounds the conditional probability of $p$ particles by
\[
 \frac{(C e^{t-bl})^p}{p!}\exp(-K(1)p(p-1)/2).
\]
Indeed there are $O(e^l)$ nodes, $l$ is bounded below on nonempty blocks and all external interactions are nonnegative. For $t\ge2$ and $p>C't$ this is at most $e^{-c_1p^2}$ for suitable constants. Thus the conditional expectation is $O(t)$. Deleting a specified occupied node shows that its conditional inclusion probability is at most its single-node weight. Summing gives a second bound $O(e^{t-bl})$. Splitting at $2t/b$ gives
\begin{equation}\label{size}
 \E |S|=M(t)=O(t^2).
\end{equation}

Write $\widehat f(\xi)=\int e^{-ix\xi}f(x)\,dx$ and use the Sobolev norm with Fourier weight $(1+\xi^2)^s$ in the squared $H^s$ norm. Fix
$\rho=\min(1,\alpha)$, $\eps=\rho/8$. For $w=1$ or $w(x)=e^{-\eps x}$ we have
\begin{equation}\label{coercive}
 \int w^2 v(K*v)\ge c_2\|wv\|_{H^{-1/2}}^2 .
\end{equation}
Here $v$ is real, cut off on the right and $O(e^x)$ on the left. For the exponential weight symmetrization gives the kernel $K(u)\cosh(\eps u)$ acting on $wv$. In
$K(u)=4\sum_{p\ge1,\ p\ {\rm odd}} e^{-p\alpha|u|}/p$
the Fourier transform of each exponential after multiplication by $\cosh(\eps u)$ is the average of $2a/(a^2+\xi^2)$ for $a=p\alpha\pm\eps$. For $w=1$ use $a=p\alpha$. The series converges in $L^1$ in the spatial variable. Its transform is comparable to
$\sum_{p\ {\rm odd}}(p^2+\xi^2)^{-1}\asymp(1+|\xi|)^{-1}$
by splitting at $1+|\xi|$. Plancherel proves \eqref{coercive}.

\section{The constrained comparison}
Set
\[
 J=\lceil t^{12/\rho}\rceil,\quad H=\lceil t^{40/\rho}\rceil,\quad
 X=\log J,\quad Y=\log H,\quad L=t+c .
\]
Fix $S_o=S\cap[H,\infty)$ and place the external charges of the continuous comparison at cell midpoints. Put
\[
 V(x)=\sum_{j\in S_o}K(x-\log(j+1/2)),\qquad
 B_o=\sum_{j\in S_o}(H/(j+1))^\alpha.
\]
By \eqref{size} and the unit-block estimate applied to dyadic index intervals $[2^l H,2^{l+1}H)$, each of bounded logarithmic length, $\E B_o=O(t)\sum_{l\ge0}2^{-l\alpha}=O(t)$.
On $x<Y$ minimize
\[
 \mathcal J(f)=\tfrac12\langle f,K*f\rangle+
 \int_{-\infty}^Y (bx-L+V(x))f(x)\,dx,\qquad 0\le f(x)\le e^x ,
\]
extending $f$ by zero to the right. The admissible set is weakly compact in $L^2$ by closedness, convexity and boundedness. Truncation of the left tail gives weak continuity of the linear term there. The quadratic term is weakly lower semicontinuous and strictly convex by \eqref{coercive}. There is a unique minimizer $f_*$. Its first variation
$K*f_*+bx-L+V$ is nonpositive where $f_*>0$ and nonnegative where $f_*<e^x$, almost everywhere, by localized variations. Each unit interval to the right of zero has mass at most $L/K(1)$, by testing at an occupied point there. The total mass to the left of zero is at most one.

\begin{lemma}\label{cells}
For admissible $f$ independently occupy cells $i<H$ with probabilities
$p_i=\int_i^{i+1} f(\log s)\,ds/s$. Let $m_f=\sum p_i$ and let $E$ be \eqref{gas} without terms involving only exterior particles. Then
\[
 |\E_p E-\mathcal J(f)|\le C\{1+(1+Y)m_f+B_o\}.
\]
\end{lemma}
\begin{proof}
The terms containing $t$ agree. The other one-body terms cost $O(1+(1+Y)m_f)$ since the density in $s$ is at most one and $\int_0^1|\log s|ds=1$.

For $0<s<v$ the pair interaction is $4\arctanh((s/v)^\alpha)$. Choose a fixed integer $D_1>20(1+\sup_j|y_j-j|)$. Pairs at index distance at most $D_1$, including the omitted within-cell term, cost $O((1+Y)m_f)$. Indeed $1-u^\alpha\ge\rho(1-u)$ for $0\le u\le1$, giving the bound $C(1+Y)+2\log^+(1/|v-s|)$ on these cells. Integrate the logarithm against the bounded density in one variable, then use $p_i$ in the other. For exterior midpoints the distance to the cut is at least $1/2$, and discrete nodes have a positive gap.

For $j-i>D_1$ and $i+1>(j+1)/2$ both derivatives along the displacement from cell points to actual nodes are $O(1/(j-i))$, by differentiation of the interaction. Summing over $j\le2H+1$ costs $O(1+Y)$ per inner $i$, weighted by $p_i$.
For $i+1\le(j+1)/2$ and $j-i>D_1$ the change is bounded by
\[
 C(i+1)^{\alpha-1}(j+1)^{-\alpha}.
\]
The argument ratio stays away from one. The change of $s^\alpha$ is $O((i+1)^{\alpha-1})$ by differentiation for large $i$ and boundedness for the remaining cells, including cell zero. Changing $v^{-\alpha}$ adds $O((i+1)^\alpha(j+1)^{-1-\alpha})$. Sum first over the smaller index using $p_i\le1$. Then
\[
 (j+1)^{-\alpha}\sum_{i<\min(j,H)}(i+1)^{\alpha-1}
 \le C\min(1,(H/(j+1))^\alpha).
\]
Summing against $p_j$ inside and the occupation indicators outside proves the bound for every $\alpha>0$.
\end{proof}

Set $f_S(x)=e^x\ind_{\{\lfloor e^x\rfloor\in S\}}$ for $x<Y$ and zero otherwise. Its cell occupations are deterministic. The conditional Gibbs distribution minimizes expected energy minus entropy by nonnegativity of relative entropy. Its entropy is bounded by
$H\log(1+1/H)+Y\E(m_{f_S}\mid S_o)$
by comparison with probabilities proportional to $H^{-|S\cap[0,H)|}$. The conditional expectation here is $O(t(1+Y))$ by the block estimate, as is $m_{f_*}$. Use the independent rounding of $f_*$ as competitor and discard its nonnegative entropy. Applying Lemma~\ref{cells} to both sides and averaging yields
$\E(\mathcal J(f_S)-\mathcal J(f_*))=O(t(1+Y)^2)$.
Expanding about $f_*$, the linear variation is nonnegative. Hence
\begin{equation}\label{fluct}
 \E\|f_S-f_*\|_{H^{-1/2}}^2=O(t(1+Y)^2).
\end{equation}
\section{The saturated region and the distant boundary}
For $u>0$ set
\[
 g(u)=\frac{2\alpha e^{-\alpha u}}{\pi\sqrt{1-e^{-2\alpha u}}},\quad
 h(u)=(1-e^{-2\alpha u})^{-1/2},\quad h_0(u)=h(u)-1.
\]
Extend each by zero on the negative half-line. Subscripts $+$ and $-$ on a kernel denote integration against arguments $x-u$ and $x+u$, respectively. The Laplace transforms at $p>0$ of $g,h$ are
\[
 \pi^{-1}\mathrm B(1/2+p/(2\alpha),1/2),\qquad
 (2\alpha)^{-1}\mathrm B(p/(2\alpha),1/2).
\]
Their product is $1/p$, so $g*h=\ind_{(0,\infty)}$. Evaluation and expansion at zero, using $\psi(1)-\psi(1/2)=2\log2$ for the digamma function, give
$\int g=1$, $\int ug=\int h_0=\mu$. Also $\int e^{-u}g(u)\,du=G$.
Substitution of $v=e^{-2\alpha u}$ yields
\[
 \int_0^\infty g(u)g(u+x)\,du
 =\frac{4\alpha}{\pi^2}\arctanh(e^{-\alpha x})\quad(x>0).
\]
Thus convolution by $K$ factors as $I g_-g_+$.

Define $a,D_0$ by the unique intersection
\[
 IG e^a=L+b\mu-ba=D_0 .
\]
Then $a=\log t+O(1)$. On the entire line form the profile
\[
 F(x)=\min(Ge^x,(L+b\mu-bx)/I),\qquad
 f_\ell=h_+ F'=F+(h_0)_+F'.
\]
Since $F(-\infty)=0$, we get $g_+f_\ell=F$. To the left of $a$, $f_\ell=e^x$ by the Laplace product at one. Everywhere $F'\le Ge^x$ almost everywhere, hence $f_\ell\le e^x$. On $a<x<Y$ the bound $F'\ge-b/I$ gives $f_\ell\ge(L-bx)/I>0$ for large $t$. Beyond $Y$ keep this signed profile, with $|f_\ell(x)|=O(t+1+|x|)$. Averaging $IF(x+u)$ against $g(u)$ gives
\[
 K*f_\ell\le L-bx,\qquad K*f_\ell=L-bx\quad(x\ge a).
\]
The integrals are absolutely convergent by exponential decay on the left, at most linear growth on the right and local integrability of the kernels.

\begin{lemma}\label{first}
The first indices contribute
\[
 2bI\sum_{j<J}(R_t)_{jj}
 =D_0^2+2bD_0-(L-bX)^2+o(t).
\]
\end{lemma}
\begin{proof}
Let $v=(f_*-f_\ell)\ind_{x<Y}$ and $w=e^{-\eps x}$. The pointwise variational inequalities give
$(K*f_*+bx-L+V)v\le0$ on the left of $Y$, whereas
$(K*f_\ell+bx-L)v\ge0$ there since $v\le0$ on the saturated portion. Subtraction yields
\[
 \int w^2 v(K*v)\le
 \int_{x<Y} w^2|v|\left(V+|K*(f_\ell\ind_{[Y,\infty)})|\right).
\]
The parenthesis is bounded by
$C e^{-\alpha(Y-x)}[t+(1+Y)|S_o|]$.
For external midpoints within logarithmic distance one use the lower bound $\log(1+1/(2H))$ on that distance. For the continuous tail use integrability of the logarithmic singularity over a unit interval. Farther away $K$ decays exponentially, and integrating its product with the linear growth bound costs $O(t+Y+1)$ after factoring out $e^{-\alpha(Y-x)}$. Since $2\eps<\alpha$, multiplication by $w^2$ leaves an exponential factor at most $e^{-2\eps Y}$. The mass of $|v|$ is $O(t(1+Y))$ by the block bounds for $f_*$ and the profile formula. Therefore \eqref{coercive} and \eqref{size} give
\[
 \E\|wv\|_{H^{-1/2}}^2=O(t^3(1+Y)^2e^{-2\eps Y}).
\]

Smooth $\ind_{[-\log t,X]}$ by convolution with a smooth probability density supported on $[-1,1]$ rescaled to radius $\delta=t^{-2}/J$. For each of $f_S,f_*,f_\ell$ the difference from the mass up to $X$ is $O(t^{-1}+J\delta)$ by the cap $e^x$. The test has $H^{1/2}$ norm $O(\sqrt{\log t})$. Indeed its transform is bounded by
$C\min(X+\log t,2/|\xi|)(1+\delta|\xi|)^{-2}$, and splitting the squared norm at $(X+\log t)^{-1},1,\delta^{-1}$ gives the claim. Multiplying the test by $w^{-1}$ increases the norm by at most a factor $Ce^{\eps X}$, by truncating the multiplier smoothly above $X+1$ and interpolating its $L^2$ and $H^1$ bounds. By duality, Cauchy--Schwarz and \eqref{fluct} the two comparisons together cost
\[
 O\left(\sqrt t(1+Y)\sqrt{\log t}
 +t^{3/2}e^{-\eps(Y-X)}(1+Y)\sqrt{\log t}\right)=o(t)
\]
since $\eps(Y-X)=(7/2)\log t+o(1)$. The integral of $f_S$ up to $X$ is exactly the occupation count below $J$. Taking expectations gives
$\sum_{j<J}(R_t)_{jj}=\int_{-\infty}^X f_\ell(x)\,dx+o(t)$.

Integrating $IF$ gives $D_0+[D_0^2-(L+b\mu-bX)^2]/(2b)$. The other term in the mass multiplied by $I$ is
\[
 \int_0^\infty h_0(u)IF(X-u)\,du=\mu(L+b\mu-bX)+O(1).
\]
Indeed $h_0$ has finite first moment and extending the linear branch past $u=X-a$ costs $O((1+t)e^{-2\alpha(X-a)})$. Combining these expressions proves the lemma.
\end{proof}

\section{Comparison of samples and integrals}
Write $\beta=\pi/\alpha$, $h_*=b/2$ and
\[
 k_0(x)=\tfrac12\sech(\alpha x/2),\quad
 r(\xi)=\widehat{k_0}(\xi)=\frac{\beta}{\cosh(\beta\xi)},\qquad
 \|f\|_{\HH}^2=\int_{\R}\frac{|\widehat f(\xi)|^2}{r(\xi)}\,\frac{d\xi}{2\pi}.
\]
The transform follows from the substitution $v=e^{\alpha x}$ and Euler's integral. The Hilbert space of finite norm has reproducing kernel $k_0(x-x')$ by Fourier inversion. Its elements extend holomorphically to $|\Im z|<\beta/2$. The squared norm is the sum of the squared boundary $L^2$ norms divided by $2\beta$, since at height $y$ the Fourier transform is $e^{-y\xi}\widehat f(\xi)$. Conversely, for a holomorphic function with uniformly bounded horizontal $L^2$ norms the same identity follows from the Cauchy--Riemann equations locally in frequency. Fatou's lemma at the edges then implies membership and dominated convergence gives strong traces. Bounded holomorphic multipliers act with norm at most their supremum, by first taking horizontal norms inside the strip.

Put
\[
 B_{\rm s}(f)=\sum_j y_j^{-1-b}|f(x_j)|^2,\qquad
 B_{\rm c}(f)=\int_{\R}e^{-bx}|f(x)|^2\,dx .
\]
For $Uf=(y_j^{-(1+b)/2}f(x_j))_j$ we have $UU^*=P$. The identity
$R_t=e^t U(1+e^t U^*U)^{-1}U^*$ gives the first of the formulas
\begin{align}
 (R_t)_{jj}&=e^{t-(1+b)x_j}
 \sup_{f\ne0}\frac{|f(x_j)|^2}{\|f\|_{\HH}^2+e^t B_{\rm s}(f)},\nonumber\\
 Q(t-bx)&=e^{t-bx}
 \sup_{f\ne0}\frac{|f(x)|^2}{\|f\|_{\HH}^2+e^t B_{\rm c}(f)}.\label{eval}
\end{align}
The second defines $Q$, restricting the supremum to finite $B_{\rm c}$. Translation shows dependence only on $t-bx$. Taking $x=0$ shows $Q$ is nondecreasing, with $Q(T)\le e^T/2$.

\begin{lemma}\label{sample}
Uniformly for $j\ge J$,
\[
 (R_t)_{jj}=(1+O(t^{-2}))y_j^{-1}Q(t-bx_j).
\]
\end{lemma}
\begin{proof}
Choose $\delta_0=\rho/2$ and $M_t(z)=\exp(-t^3e^{-\delta_0 z})$.
As $\delta_0\beta/2\le\pi/4$, this contracts the space norm even when $\alpha<1$, and $e^{-h_*z}M_t(z)$ is uniformly bounded on the strip for $t\ge2$. For $H_f=e^{-h_*x}M_t f$ split the Fourier integral at $|\xi|=10t/\beta$. Since $\sup_{|\xi|>10t/\beta}\xi^2 r(\xi)=O(e^{-6t})$,
\[
 \|H_f'\|_2\le Ct\|H_f\|_2+Ce^{-3t}\|f\|_{\HH}.
\]
Let $p(s)=s^{-1}|H_f(\log s)|^2$ and $M_0=\lceil t^3\rceil$. The sum of $p(y_j)$ for $j<M_0$ and the integral of $p$ up to $M_0$ are $O(e^{-c_3 t^{3/2}})\|f\|_{\HH}^2$. Indeed $3-3\delta_0\ge3/2$, half the exponential absorbs $s^{-1-b}$ at zero, and the sum uses $\sum y_j^{-1-b}<\infty$ and bounded point evaluation. For $j\ge M_0$ the intervals joining each cell $[j,j+1]$ to $y_j$ have bounded overlap and lie above $M_0/2$. The total absolute error on these cells is at most
\[
 C\int_{M_0/2}^\infty |p'(s)|\,ds
 \le\frac{2C}{M_0}(\|H_f\|_2^2+2\|H_f\|_2\|H_f'\|_2)
\]
by differentiating $p$ and changing variables. As $\|H_f\|_2^2=B_{\rm c}(M_t f)$, Young's inequality yields
\[
 |B_{\rm s}(M_t f)-B_{\rm c}(M_t f)|
 \le Ct^{-2}B_{\rm c}(M_t f)+Ce^{-2t}\|f\|_{\HH}^2 .
\]
For $j\ge J$ the mask equals $1+O(t^{-3})$ at $x_j$. Test each supremum in \eqref{eval} and the preceding line of that display with the masked competitor from the other. Both forms decrease on masking. In the reverse comparison absorb $Ct^{-2} B_{\rm c}(M_t f)$ into the left side. Each denominator thus increases by at most a factor $1+O(t^{-2})$, giving the result.
\end{proof}
\section{The continuous evaluation problem}
The strip for the physical variable has half-width $\beta/2$. In the Fourier variable we now use height $h_*=b/2$, which can be arbitrarily different.

\begin{proposition}\label{continuous}
As $T\to+\infty$,
\[
 Q(T)=(T+c)/I+o(1).
\]
\end{proposition}
\begin{proof}
\textit{Analytic factor.}
On $0<\Im z<h_*$ take $\mathcal U=e^W$, with $\Re W$ equal to zero on the lower edge and to $\ell(\xi)=\tfrac12\log r(\xi)$ on the upper edge. Explicitly, at height $y$ convolve $\ell$ with
\[
 \mathcal P_y(v)=
 \frac{\sin(\pi y/h_*)}{2h_*(\cosh(\pi v/h_*)+\cos(\pi y/h_*))}.
\]
This is the strip Poisson kernel for the upper edge. Direct integration gives mass $y/h_*$, and it tends to a unit point mass as $y\uparrow h_*$. The harmonic conjugate exists by simple connectivity. The first absolute moments are uniformly bounded by splitting at $|v|=1$ and using exponential tails. Hence
\[
 |\Re W(z)|\le C(1+|\Re z|),\quad
 |\mathcal U(\xi)|=1,\quad |\mathcal U(\xi+ih_*)|^2=r(\xi),\quad
 |\mathcal U|\le\max(1,\sqrt\beta).
\]
The last inequality uses $\ell\le\tfrac12\log\beta$ and positivity of the kernel. It allows $r(0)>1$. The real analytic data give local continuation through the edges by reflection after subtracting a local analytic extension of the real boundary data. In particular $W(z)=-\overline{W(\bar z)}$ across the lower edge.

For $\Re z\to\pm\infty$ uniformly on $|\Im z|\le h_*/2$ there are real $c_\pm$ and $\gamma>0$ such that
\begin{equation}\label{phase}
 W(z)=-\frac{ic z}{2h_*}\ \pm\frac{i\beta z^2}{4h_*}
       +ic_\pm+O(e^{-\gamma|\Re z|}).
\end{equation}
Indeed $\ell(\xi)=(c-\beta|\xi|)/2+O(e^{-2\beta|\xi|})$ since $c=\log(2\beta)$. At each end subtract the harmonic continuation $y(c\mp\beta\xi)/(2h_*)$ of the corresponding affine data. For $0\le y\le3h_*/4$ the real remainder is exponentially small. On $|v|\le|\xi|/2$ this follows from the error of the affine approximation, and outside this range the kernel has exponential tails against the linearly growing difference. After reflection, an interior gradient estimate on fixed-radius disks bounds the derivative of the analytic remainder exponentially on the smaller strip. Integration horizontally gives a limiting imaginary constant at each end. Vertical integration shows that the constants are independent of height.

\par\medskip\noindent\textit{An isometry.}
For $f\in\HH$ with $B_{\rm c}(f)<\infty$ set $F_1=e^{-h_*x}f$ and define $\widehat{F_1}=\mathcal U\widehat{g_1}$ on the lower edge. This gives a bijection with $g_1\in L^2((1+e^{bx})\,dx)$ satisfying
\begin{equation}\label{iso}
 B_{\rm c}(f)=\|g_1\|_2^2,\qquad \|f\|_{\HH}^2=\int e^{bx}|g_1(x)|^2\,dx .
\end{equation}
Here are details of surjectivity and division. For $v,e^{h_*x}v\in L^2$, the transforms of $e^{yx}v$ form a holomorphic function in the strip with uniformly bounded horizontal $L^2$ norms and strong boundary traces. This follows first in the interior by exponential integrability on either side of zero, then at the edges by dominated convergence in $L^2$. Conversely the inverse transform $v_y$ of each horizontal slice of such a holomorphic function satisfies $\partial_yv_y=xv_y$ in distributions locally in $x$. Thus $v_y=e^{yx}v_0$ for a common $v_0$. Fatou gives both endpoint norms and then dominated convergence gives the traces.

Starting with $g_1$, multiplication by the bounded $\mathcal U$ is allowed, and its upper modulus cancels the factor $1/r$ in the norm of $f=e^{h_*x}F_1$. Conversely $\widehat{F_1}$ has upper trace $\widehat f$. Apply the strip argument to
$e^{-\delta z^2}\widehat{F_1}(z)/\mathcal U(z)$, $0<\delta<1$.
For each $\delta$ the multiplier is bounded by the linear growth estimate on $|\Re W|$ and Gaussian decay. Both edge norms are bounded independently of $\delta$ by the two boundary moduli and $e^{\delta h_*^2}\le e^{h_*^2}$. H\"older interpolation of $\|e^{yx}v_0\|_2$ gives the same bound throughout the strip. Fatou as $\delta\downarrow0$ gives bounded horizontal norms for the quotient. Its traces are the pointwise quotients of the respective traces, by local convergence on compact intervals. This proves \eqref{iso} by Plancherel.

Let $u$ be the distributional inverse transform of $\mathcal U$ on the real axis. For $0<y<h_*/2$, $e^{yx}u$ is in $L^2$ with transform $\mathcal U(\xi+iy)$. Indeed the shifted function is square integrable by \eqref{phase} and contour shifting against the transforms of smooth compactly supported tests identifies its inverse. Thus $u$ is locally square integrable. For $g_1$ smooth and compactly supported, $F_1=u*g_1$. At $x=0$ the evaluation is $\int u(-v)g_1(v)\,dv$. Since $(1+e^{-T-bv})^{-1}\le C_Te^{2yv}$, the functional extends by density in the weighted norm. Computing its squared dual norm in $L^2((1+e^{bx-T})\,dx)$ gives from \eqref{eval}
\begin{equation}\label{rep}
 Q(T)=\int_\R\frac{|u(v)|^2}{1+e^{-T-bv}}\,dv .
\end{equation}
In particular $Q$ is continuous by domination on compact $T$ intervals.

\par\medskip\noindent\textit{Inversion.}
For real $0<s<1/2$, Tonelli, Euler's integral and Plancherel at height $h_*s$ give
\[
 \int_\R e^{-sT}Q(T)\,dT=\frac{\pi}{\sin\pi s}\mathcal A(s),\qquad
 \mathcal A(s)=\frac1{2\pi}\int_\R B_s(\xi)\,d\xi ,
\quad B_s(\xi)=e^{W(\xi+ih_*s)-W(\xi-ih_*s)} .
\]
Indeed the integral over $T$ produces the weight $e^{bsv}$ in \eqref{rep}. Reflection gives $B_s(\xi)=|\mathcal U(\xi+ih_*s)|^2$ for real $s$. The identity continues holomorphically to $0<\Re s<1/2$ by local domination. For $0\le\Re s\le1/4$, $|B_s|\le\max(1,\beta)$ by reflection, using the product of moduli at the two real shifts $\xi\pm h_*\Im s$ at height $h_*\Re s$. When $|\xi|\ge 2+2h_*|\Im s|$, \eqref{phase} gives
\[
 B_s(\xi)=e^{s(c-\beta|\xi|)}(1+O(e^{-\gamma|\xi|/2})).
\]
Integrating the model exponential and using $I=\pi\beta$ yields
\[
 \mathcal A(s)=\frac{e^{cs}}{Is}+\mathcal B(s).
\]
Here $\mathcal B$ is the integral of the difference divided by $2\pi$. It extends continuously to the imaginary axis and is $O(1+|\Im s|)$ by the central interval length and the tail bound. In a small disk about zero the difference also permits $\Re s<0$ with $\beta|\Re s|<\gamma/2$. Thus $\mathcal B$ is holomorphic there and $\mathcal B(0)=0$. The principal part of the transform of $Q$ is $(s^{-2}+cs^{-1})/I$.

Subtract a smooth function of $T$ vanishing below zero and equal to $(T+c)/I$ above one. Its bilateral Laplace transform has the same principal part and is $O(|s|^{-2})$ for $|\Im s|\ge1$ by two integrations by parts, since its second derivative has compact support. The difference of transforms has an integrable majorant in $\Im s$ uniform on $0<\Re s\le1/4$, by cancellation at zero and the sine factor at infinity. Apply Fourier inversion on vertical lines, then pass to the imaginary axis for fixed $T$ by dominated convergence. The Riemann--Lebesgue lemma now gives the claimed $o(1)$.
\end{proof}

\section{Matching, removal of smoothing and inversion}
The function $z^{-1}Q(t-b\log z)$ is decreasing. By \eqref{grid} a comparison with sums shifted by fixed integers and then with the integral costs $O(t/J)$ at the cut. Lemma~\ref{sample}, Proposition~\ref{continuous} and $Q(T)\le e^T/2$ for negative $T$ give
\[
 \sum_{j\ge J}(R_t)_{jj}
 =\frac1b\int_{-\infty}^{t-bX} Q(T)\,dT+O(t/J+1)
 =\frac{(L-bX)^2}{2bI}+o(t).
\]
The relative error contributes $O(1)$ since the integral is $O(t^2)$. Adding Lemma~\ref{first} cancels the cutoff term exactly. Thus
\[
 2bI M(t)=D_0^2+2bD_0+o(t),\qquad D_0+b\log D_0=t+\gamma_0.
\]
The second equality follows from $a=\log(D_0/(IG))$. Hence $D_0=t-b\log t+\gamma_0+o(1)$ by substitution and monotonicity. This proves \eqref{count} for $M$.

To remove the smoothing let $a_k=-\log\lambda_k(P)$, $p(x)=(1+e^{-x})^{-1}$ and $\ell_0=p'$. Then $M(t)=\sum_k p(t-a_k)$ and
$[M(t+h)-M(t)]/t\to h/(bI)$ for every fixed $h$. Each $a_k\in[v,v+1]$ contributes at least $p(1)-p(-1)$ to $M(v+2)-M(v-1)$. The number in this interval is therefore $O(1+|v|)$, using also the lower bound on the $a_k$. The measures
$\eta_t=t^{-1}\sum_k\delta_{a_k-t}$ for $t\ge1$ have masses $O(1+|j|)$ on $[j,j+1]$. They are vaguely relatively compact. For any limit $\eta$ along $t\to\infty$ and fixed $x,h$,
\[
 \int [p(x+h-y)-p(x-y)]\,d\eta(y)=\frac h{bI},
\]
by the fixed-increment estimate at $t+x$ and uniform exponential tail control. Division by $h$ and passage to zero give $\ell_0*\eta=1/(bI)$. Euler's beta integral gives $\widehat{\ell_0}(\xi)=\pi\xi/\sinh(\pi\xi)$ with limit one at zero. The measure $\eta-dy/(bI)$ is tempered. Its transform vanishes by local division by $\widehat{\ell_0}$ on compactly supported smooth tests. The limit is unique. Consequently
\[
 \frac{N(t)-M(t)}t=
 \int(\ind_{\{y<0\}}-p(-y))\,d\eta_t(y)\longrightarrow0
\]
by the same uniform tail bound, absence of a limiting atom at zero and oddness almost everywhere. This proves \eqref{count} with the strict convention.

Finally let $R=\sqrt{2bIk}$ and $t_k=R+b\log R-\gamma_0-b$. The explicit part of \eqref{count} at $t_k$ equals $2bIk+o(R)$. At $t_k\pm\delta$ it changes by $\pm2R\delta+o(R)$ for any fixed $\delta>0$. Thus $N(t_k-\delta)<k\le N(t_k+\delta)$ eventually, proving $a_k=t_k+o(1)$. Exponentiation gives \eqref{law} and completes Theorem~\ref{main}.
\section{Applications}\label{apps}
\subsection{Diffusion Gramians}
At $\alpha=2$, $m=0$, $b=1$, we have $I=\pi^2/2$ and $G=\mathrm B(3/4,1/2)/\pi$. The physical Gramian of $\sqrt2\exp(-\pi^2 y_j^2 s)$ on the half-line is $(2/\pi^2)P$. Theorem~\ref{main} gives
\[
 \lambda_k((2/\pi^2)P)\sim C_* k^{-1/2}e^{-\pi\sqrt k},
 \qquad C_*=\frac{2}{\pi^2}C(2,1)=\sqrt2\,eG=2.9322247\ldots .
\]
Integral comparison gives $2\sum_{k>n}\lambda_k((2/\pi^2)P)\sim (4C_*/\pi)e^{-\pi\sqrt n}$. The interpretation in terms of model reduction uses the separate system argument in \cite{Z24}.

\subsection{Repeated integration}
\begin{proof}[Proof of Corollary~\ref{mom}]
We recall the reduction in \cite[Sections 5.1 and 5.4]{HM}. Let $\Pi_m$ denote orthogonal projection onto the polynomials of degree less than $m$ on $(0,1)$. Fubini gives the $j$th row function
\[
 K_{j,m}(u)=\int_u^1 x^{j-1}\frac{(x-u)^{m-1}}{(m-1)!}\,dx
 =\frac{(-1)^m u^{j+m-1}}{(j)_m}+Q_{j,m}(u),\qquad
 (j)_m=\prod_{a=0}^{m-1}(j+a).
\]
Indeed the $m$th derivative is $(-1)^m u^{j-1}$, so $\deg Q_{j,m}<m$. Also $|K_{j,m}|\le1/[j(m-1)!]$, proving the Hilbert--Schmidt property. With $A_\perp=A_m(1-\Pi_m)$,
\[
 A_m A_m^*=A_\perp A_\perp^*+A_m\Pi_m A_m^*,\qquad
 \operatorname{rank}(A_m\Pi_m A_m^*)\le m.
\]
For $p,s\ge m$ integers the Schur complement of the Gram matrix of $1,u,\ldots,u^{m-1}$ gives
\[
 \langle(1-\Pi_m)u^p,(1-\Pi_m)u^s\rangle
 =\frac1{p+s+1}\prod_{h=0}^{m-1}
 \frac{(p-h)(s-h)}{(p+h+1)(s+h+1)} .
\]
To see this, append $p$ to the row exponents and $s$ to the column exponents. Divide the resulting Cauchy determinant by the original one. The two new Vandermonde products give the numerators, and the new row and column denominators give the stated factors. With $p=i+m-1$, $s=j+m-1$ we obtain
\begin{equation}\label{project}
 (A_\perp A_\perp^*)_{ij}=
 \frac1{(i+m)_m(j+m)_m(i+j+2m-1)},\qquad i,j\ge1 .
\end{equation}

Take $\alpha=1$, $b=2m$ and $y_{j-1}=j+m-1/2$. Then \eqref{project} is $\Delta P\Delta$ with diagonal entries $\Delta_{j-1,j-1}=y_{j-1}^m/(j+m)_m$ tending to one from below. To make the comparison precise, discard the first $l$ rows and columns. On this tail the entries lie in $[\delta_l,1]$ with $\delta_l\to1$. The eigenvalues of the compressed product are between $\delta_l^2$ and one times the corresponding eigenvalues of the compression of $P$, by the min--max principle with the change of variable $v=\Delta u$. Interlacing for compression and the positive rank-at-most-$m$ term gives, for $k>l+m$,
\[
 \delta_l^2\lambda_{k+l}(P)\le \sigma_k(A_m)^2\le\lambda_{k-l-m}(P).
\]
For fixed $l,m$ the ratios of both shifted eigenvalues to $\lambda_k(P)$ tend to one by \eqref{law}. Take $k\to\infty$ and then $l\to\infty$. Substituting $I=\pi^2$, $G=2/\pi$ and $\mu=\log2$ yields
\[
 C(1,2m)=2\pi(2e/\sqrt m)^{2m}.
\]
The square root gives \eqref{moment}. At $m=1$ this is $e\sqrt{8\pi}\,k^{-1/2}e^{-\pi\sqrt k}$ as in \cite{Z25}.
\end{proof}

\paragraph{An unresolved shift.}
For $v>0$ write
\[
 q(v)=\sqrt{1+2Iv/b}-1,\qquad
 \Lambda(v)=b\left[q(v)+\log\frac{bq(v)}{IG}-\mu\right]+\log\alpha .
\]
Since $bq(k-1/2)=\sqrt{2bIk}-b+O(k^{-1/2})$, we have
$\Lambda(k-1/2)-\log(2\pi)=t_k+O(k^{-1/2})$.
On the grid $y_j=j+1/2$ put
\[
 \mathcal E_k=\frac{\lambda_k(P)}{2\pi}
 \exp\{\Lambda(k-1/2+\alpha/(24b))\}-1 .
\]
Is $\mathcal E_k=O(k^{-\min\{1,(1+\alpha)/2\}})$ for every fixed $\alpha,b>0$?
Theorem~\ref{main} gives only $o(1)$ for this error and cannot distinguish any two fixed shifts. We make no such conjecture for arbitrary perturbations.

For $(\alpha,b)=(0.4,1),(0.5,1),(0.75,1.3),(0.9,1.5)$, the computed slopes
$\log_2|\mathcal E_{200}/\mathcal E_{400}|$ are $0.715,0.764,0.889,0.966$,
respectively. These are close to $(1+\alpha)/2$. This finite-range observation motivates the question. It neither establishes the proposed rate nor rules out $O(k^{-1})$ at larger indices. The script \texttt{shift.py} uses the method of Section~9.

\clearpage
\section{Numerical checks}
The first table divides the computed eigenvalue by the right side of \eqref{law}. The two grids start at $j=0$. The contrast at $(1,2)$ illustrates how much a bounded shift can matter at finite index.
\begin{center}
\begin{tabular}{rr rrr rrr}
\toprule
&&\multicolumn{3}{c}{$y_j=j+1/2$}&\multicolumn{3}{c}{$y_j=j+1$}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
$\alpha$&$b$&$k=20$&$50$&$100$&$k=20$&$50$&$100$\\
\midrule
0.5&1&1.41994&1.24703&1.16882&1.06221&1.03076&1.01827\\
0.75&1.3&1.42088&1.24571&1.16721&1.04032&1.02073&1.01290\\
1&2&1.53735&1.30530&1.20507&1.06726&1.03976&1.02722\\
2&1&1.21509&1.12749&1.08739&1.00538&1.00361&1.00263\\
4&0.5&1.05410&1.03247&1.02237&0.95938&0.97424&0.98177\\
\bottomrule
\end{tabular}
\end{center}
The second table uses singular values of the full $A_m$ divided by \eqref{moment}. It includes the polynomial contribution.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$m$&$k=20$&$50$&$100$\\
\midrule
1&1.04112&1.02261&1.01491\\
2&0.88979&0.91915&0.93923\\
3&0.70250&0.78160&0.83467\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Reproducibility.}
The scripts use $2^N$ indices with discrete Gaussian quadrature of order $p$ on dyadic blocks, retaining small blocks exactly. A pivoted Cauchy factorization with $r_0$ columns uses the following identity. For entries $v_i v_j/(x_i+x_j)$, pivoting at $h=x_l$ gives the column $\sqrt{2h}\,v_i/(x_i+h)$ and leaves the same form with $v_i$ replaced by $v_i(x_i-h)/(x_i+h)$. The weights include the square roots of the quadrature masses. The first table uses $(N,p,r_0)=(208,25,330)$ and changes by less than $2.7\cdot10^{-7}$ from $(175,20,290)$.

For $A_m$ we append to the factor of \eqref{project} the images of the first $m$ orthonormal shifted Legendre polynomials. For degree $l<m$ the entry before quadrature scaling is
\[
 \sqrt{2l+1}\sum_{a=0}^l(-1)^{l-a}\binom la\binom{l+a}a
 \frac{a!}{(a+m)!(j+a+m)},\qquad j\ge1,
\]
by expanding the polynomial and integrating monomials. Calculating these columns and their inner products in ordinary double precision can substantially distort the small singular values. We form the factor, its column Gram matrix and the Cholesky factor of that matrix in multiprecision arithmetic, rounding to midpoints. The quadrature nodes and masses and the final one-sided Jacobi SVD use double precision. The runs $(N,p,r_0,\text{bits})=(99,21,185,448)$ and $(116,26,213,512)$ differ by less than $3.3\cdot10^{-12}$ in the reported ratios. These differences measure numerical stability only. They give no certified bounds for the infinite operators.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing and checking the mathematical arguments, drafting the manuscript and preparing the numerical code.

\end{document}